\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs,xcolor,fancyhdr}
\definecolor{ink}{HTML}{14314E}
\definecolor{link}{HTML}{006862}
\usepackage[colorlinks=true,linkcolor=link,urlcolor=link,citecolor=link,pdfauthor={Daniel Cahill},pdftitle={Minimum Wiener polarity of chemical trees with a prescribed number of segments}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\wpT}{W_{\mathrm p}}
\newcommand{\pp}[1]{(#1)^+}

\newcommand{\dd}{\mathrm d}
\title{\color{ink}\bfseries Minimum Wiener polarity of chemical trees\\with a prescribed number of segments}
\author{Daniel Cahill}
\date{30 December 2026}
\begin{document}
\maketitle
\begin{abstract}
For each feasible order and number of segments, we determine the least number of unordered pairs at distance three in a tree of maximum degree at most four. The minimum requires at most five scalar evaluations. We characterize every extremizer by its degree counts, the types of its internal segments and the distribution of subdivisions. An exact realization lemma ensures that every optimizing type profile occurs. We also recover the known minimum at a fixed number of branching vertices and specify its equality cases under the degree bound.
\end{abstract}

\section{The problem}
A chemical tree is a finite simple tree of maximum degree at most four.
Its Wiener polarity index $\wpT$ counts unordered pairs of vertices at distance three.
A segment is a nontrivial path whose ends have degree different from two and whose interior vertices all have degree two. A branching vertex has degree at least three.

Noureen, Bhatti and Ali \cite{alkanes} call the minimization at fixed order and a prescribed number of segments or branching vertices Problem B. Theorem 5.5 of the preprint gives a necessary condition in the segment problem for $7\le k\le n-2$. Their related work \cite{all} determines minima for trees without the degree cap. That distinction matters for segments. For instance, an unrestricted star on eleven vertices has ten segments and index zero, whereas a chemical tree of this order with ten segments must contain an adjacent pair of branching vertices. For branching counts the unrestricted minimum can already be attained at maximum degree three when there are at least two branching vertices.

Counting the two end edges of a three-edge path for each choice of its middle edge gives the familiar identity
\begin{equation}\label{middle}
 \wpT(T)=\sum_{uv\in E(T)}(\dd(u)-1)(\dd(v)-1).
\end{equation}
The two choices are independent since $T$ is a tree, and the endpoints specify the path uniquely.

Let $n$ and $k$ denote the order and segment count. For $n=1$ the only possibility is $k=0$ with index zero. For $n\ge2$ the case $k=1$ gives the path with index $\max(0,n-3)$. For a nonpath put
\[
 K=k-1,\qquad s=n-k-1,\qquad A=n_3,\quad B=n_4,\quad E=A+B-1,
\]
where $n_i$ counts vertices of degree $i$. Suppression of degree-two vertices leaves a tree with $k$ edges. Indeed a loop or parallel pair would lift to a cycle. The degree sum gives
\begin{equation}\label{budget}
 n_1=2+A+2B,\qquad n_2=s,\qquad 2A+3B=K.
\end{equation}
The branching vertices induce a tree $H$ in the suppressed tree, since a leaf cannot lie inside a path. Thus $H$ has $E$ edges. Label its vertices by their degrees in the original tree.

Conversely, take a path on $A+B\ge1$ labelled vertices, attach fresh leaves to reach each label, and insert $s$ vertices of degree two on its edges, allowing the pendant edges as well. Every $K\ge2$ has a representation in \eqref{budget}, by taking $B=0$ for even $K$ and $B=1$ for odd $K$. Thus precisely $3\le k\le n-1$ occur for nonpaths. If $E=0$ the suppressed tree is a star of degree $k=3$ or $4$. Its minimum is zero for $s=0$ and $s+k-2$ otherwise, with all subdivisions on one edge when $s>0$, as shown below.

\section{The fixed-segment theorem}
Write $t^+=\max(0,t)$. Throughout this section $5\le k\le n-1$, so $E\ge1$.
Let $B$ range over the integers $0\le 3B\le K$ with $B\equiv K\pmod 2$ and set $A=(K-3B)/2$. Put $T=2A+1-B$, $D=B-A-2$ and $P=\pp{s-E}$. Define
\begin{equation}\label{formula}
 f(A,B,s)=
 \begin{cases}
 4E+P & B=0,\\
 9E-3\min(s,E)+P & A=0,\\
 2K-4-\min(s,B)+P & AB>0,\ D\le0,\\
 2K-4-\min(s-D,A+2)+P & AB>0,\ 0<D\le s,\\
 K+5B-8-2s & AB>0,\ s<D,\ T+s\ge0,\\
 9B-9-3s & AB>0,\ s<D,\ T+s<0.
 \end{cases}
\end{equation}
For $AB>0$ the small and large ranges are given by $5B\le K+4$ and $5B>K+4$, respectively.
Form $\mathcal C$ by taking the feasible pure choices $B=0$ and $A=0$, the largest small $B\le s$, the smallest small $B\ge s$, and the smallest large $B$. Omit nonexistent choices. Each range is an interval intersected with one parity class, so its endpoints require only rounding. Equivalently, one can retain extra valid candidates when an interval is empty, provided the list still contains every specified endpoint. Such a candidate cannot lower the true minimum.

\begin{theorem}\label{main}
The minimum at fixed $n,k$ is
\[
 M=\min_{B\in\mathcal C} f((K-3B)/2,B,s).
\]
The following conditions characterize equality.
\begin{enumerate}
\item Choose any feasible $B$ for which $f(A,B,s)=M$, including any ties outside $\mathcal C$.
\item Let $x,y,z$ count the edges of $H$ of types $33,34,44$, respectively. For a pure choice all edges have the sole available type. Otherwise put
\[
 L=\max(0,A-3B-1),\qquad U=A-1,\qquad [t]=\max(L,\min(U,t)).
\]
The exact allowed counts are
\begin{align*}
 [\min(\max(T,E-s),T+s)] &\le x\le [T+s],\\
 z&=\pp{x-T},\qquad y=E-x-z .
\end{align*}
Every indicated profile occurs by Lemma~\ref{real}. All trees $H$ with these labels and counts and degrees at most their labels are allowed.
\item Complete the labels with leaves. Leave every pendant edge unsubdivided. If $s\le E$, subdivide $s$ distinct internal edges once, taking types $44$, $34$, $33$ in that order. Ties within a type are free. If $s>E$, subdivide every internal edge once and place the remaining subdivisions arbitrarily on those internal paths.
\end{enumerate}
\end{theorem}

\section{Exact realization and optimal subdivision}
\begin{lemma}\label{real}
For $A,B>0$ the feasible internal counts are exactly the nonnegative integers satisfying
\[
 x+y+z=E,\quad x<A,\quad z<B,\quad y\ge1,\quad
 2x+y\le3A,\quad 2z+y\le4B.
\]
\end{lemma}
\begin{proof}
The two monochromatic graphs are forests. Connectivity forces a cross edge, and the incidence counts cannot exceed the available degrees. This proves necessity.

On the $A$ vertices form one path with $x$ edges and leave the remaining vertices isolated. Do the same with $z$ edges on the $B$ vertices. The numbers of components are $a=A-x$ and $b=B-z$, so $y=a+b-1$. A component of order $u$ on the first side has $u+2$ free incidences. On the second side it has $2u+2$. Assign one incidence to every component and distribute the remaining incidences on each side up to the capacities, reaching total $y$ on each side. Both totals are attainable by the displayed inequalities.

These positive bipartite degrees have a tree realization. For two components this is immediate. Otherwise the sum of all degrees is twice the number of components minus two, so some component has degree one. The opposite side must have a vertex of degree at least two. Indeed if all its degrees were one, the side of the chosen leaf would consist of that leaf alone and both sides would have size one. Remove the leaf and lower one opposite degree of at least two by one. Induction applies to the remaining positive degrees. Restoring the leaf completes the tree.

Expand the components, distributing incidences to individual vertices with unused capacity. Distinct component pairs ensure simplicity. The expanded graph is connected with $E$ edges and hence a tree. Attaching fresh leaves completes every label.
\end{proof}

A second construction uses only leaf additions. Write $u=3A-2x-y$ and $v=4B-2z-y$. Since $u+v=A+2B+2$, for $A+B\ge2$ either a present type three has $u\ge2$ or a present type four has $v\ge3$. In the first case remove a type-three vertex and one $33$ edge if $x>0$, otherwise one cross edge. In the second case do the same with type four, preferring a $44$ edge. The residual capacity on the removed side decreases by two or three for a same-type removal, respectively. For a cross removal it decreases by the same amount and the opposite capacity increases by one. The forest bounds persist, allowing the removed side to become empty. Indeed a cross removal on the first side has $x=0$, and if $A=1$ the edge sum and $z<B$ force $y=1$ by $u\ge2$. The second side is symmetric. Reverse these reductions from one vertex. At every step the parent type has a free incidence, so a fresh vertex can be attached without a cycle.

\begin{lemma}\label{placement}
For fixed internal counts the least index is
\begin{align}
 F(x,z)&=6E-2x+3z-3\min(s,z)\notag\\
 &\quad-\min(\pp{s-z},E-x-z)+\pp{s-E}.\label{raw}
\end{align}
Its equality cases are exactly the placements of Theorem~\ref{main}.
\end{lemma}
\begin{proof}
By \eqref{middle} an edge with endpoint labels $i,j$ contributes $(i-1)(j-1)$ before subdivision and $i+j-3+\ell$ after $\ell\ge1$ subdivisions. The first subdivision thus saves $0,1,3$ on types $33,34,44$, respectively. A first pendant subdivision costs at least two. All subsequent subdivisions cost one.

Moving every subdivision of a used pendant edge to an internal edge strictly improves the index, since the last removal saves at least two and each insertion costs at most one. A repeated subdivision while another internal edge is unused also permits strict improvement. Among distinct first subdivisions, exchanging any lower saving for a higher one strictly improves the value. These operations exhaust all departures from the stated rule. The unsubdivided cost is $4x+6y+9z$, which gives \eqref{raw} after subtracting the savings and adding the excess. For a star all edges are pendant and every used edge costs its subdivision count plus $k-2$. This proves the earlier star assertion.
\end{proof}

\section{Proof of Theorem~\ref{main}}
Substitute $y=E-x-z$ in Lemma~\ref{real}. Besides $0\le x\le U$ and $0\le z\le B-1$, the capacities require
\[
 x-T\le z\le x+3B-A+1.
\]
The two forest bounds already imply $y\ge1$. The smallest feasible $z$ is $z_0=\pp{x-T}$ precisely for $L\le x\le U$. Indeed $x-T\le B-A-2<B-1$ and the upper incidence bound exceeds $x-T$ by $2B+A+2$. Its nonnegativity is exactly the remaining restriction on $x$.

At fixed $x$, increasing $z$ by one raises the base cost by three. If $z<s$, the saving on type $44$ increases by three and that on $34$ falls by one, since both arguments of the minimum fall by one. If $z\ge s$ the savings are unchanged. Thus every minimum has $z=z_0$.

For a feasible increment of $x$ with $x<T$, the base cost falls by two and the savings fall by at most one. For $x\ge T$ the increment raises $z_0$ by one, lowers $y$ by two and raises the base by one. When $z_0\ge s$ the cost rises by one. Otherwise, writing $l=s-z_0$, the change in $\min(l,y)$ is $-1$ for $l<y$ and $-2$ for $l\ge y$. Consequently the cost falls by one for $x<E-s$ and is flat for $x\ge E-s$ in this last regime. The first nondecreasing step starts at $\min(\max(T,E-s),T+s)$ and the first strictly increasing step at $T+s$, before restricting to $[L,U]$. Clamping gives exactly the interval in the theorem.

For the value choose its right endpoint $x=[T+s]$. If $D\le0$, then $x=U$ and $(y,z)=(B,0)$. For $D>0$ one has $L=0$ and $U-T=D$. If $s\ge D$, take $x=U$ and $(y,z)=(A+2,D)$. If $s<D$, the excess term vanishes and $(x,z)$ is $(T+s,s)$ for $T+s\ge0$ and $(0,-T)$ otherwise. Substitution gives all four mixed rows of \eqref{formula}. The two pure rows follow immediately from Lemma~\ref{placement}.

Finally, $E=(K-B)/2-1$. In the small mixed range, increasing $B$ by two while staying at or below $s$ lowers the negative minimum term by two and raises $P$ by at most one. At or above $s$ the value is nondecreasing. In the large mixed range $D=(5B-K-4)/2$ increases and $T=K-4B+1$ decreases. In the first large branch both $s-D$ and $A+2$ strictly decrease while $P$ cannot decrease. The other branches have slopes five and nine. The continuous pieces agree at $s=D$ and at $T+s=0$, respectively, by substitution. Hence the least large $B$ suffices. Together with the two pure possibilities this proves the claimed bound on the number of evaluations. Lemmas~\ref{real} and \ref{placement} prove attainment and both directions of equality. \qed

\section{The known branching-count minimum}
Fix $b=A+B\ge2$ with $n\ge2b+2$, and write $s_0=n-2-2b$, so $s=s_0-B$ and $E=b-1$. Theorem 2 of \cite{all} gives the unrestricted minimum
\[
 \max(4b-4,n+b-5).
\]
Here is a direct verification with the chemical equality cases. Each internal segment contributes at least four. A second bound comes from the respective costs $3+\ell,4+\ell,5+\ell$ for the three internal types, with equality exactly for $\ell\ge1$. Pendant costs are at least $\ell$, with equality only at zero. Thus
\[
 \wpT\ge3E+y+2z+s\ge3E+B+s=n+b-5.
\]
Indeed $y+z=E-x\ge B$ in the mixed case, and in the pure type-four case $2E\ge b$. A path of $b$ type-three vertices completed with leaves and optimally subdivided realizes $4E+\pp{s_0-E}$, the stated maximum.

If $s_0\le E$, equality requires $B=0$ since every type-four vertex meets an internal segment of cost at least five. All $s_0$ subdivisions occupy distinct internal edges. If $s_0>E$, equality requires every internal edge to be subdivided, no pendant edge to be subdivided, and $y+2z=B$. The latter condition gives either $B=0$, or the mixed profile $x=A-1$, $y=B$, $z=0$, $B\le A+2$, or $A=0$ and $b=2$. In each case $s\ge E$ is required and all excess may be distributed freely among the internal paths. For $b=1$ the star calculation gives zero at orders four and five, attained by the respective unsubdivided stars. At $n\ge6$ the value is $n-3$, with either allowed degree and all subdivisions on a single arm. For $b=0$ only paths occur.

\paragraph{Research and verification.}
Daniel Cahill directed the research. AI systems contributed to the mathematical arguments, checks, formalization and writing. The proof given here is an ordinary mathematical proof. The accompanying Lean 4 project proves the fixed-segment minima, including attainment, and the equality test on actual trees. It also recovers the branching minimum for $b\ge2$. The alternative component construction and the assertion that each named internal type triple can be read back from its constructed graph are ordinary arguments. The formal witness for attainment records degree counts and the index. Independent human peer review remains outstanding.

\par\medskip\noindent\textbf{AI tools.} OpenAI GPT-6.2 Astra and GPT-6.3 Astra were used in research, proof development, formalization, verification and manuscript writing. The accompanying Lean verification covers the precise formal statements documented in the proof project; independent human peer review is not claimed.
\end{document}